\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{ink}{RGB}{20,64,79}
\newcommand{\runningtitle}{Growth Rate Spectra across Characteristics}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Growth Rate Spectra across Characteristics},
  pdfsubject={Generation length for integral multilinear identities},
  pdfkeywords={Generation length, arithmetic specialization, bounded density, finite bases}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\newcommand{\RR}{\mathcal R}
\newcommand{\FF}{\mathcal F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\fp}{\mathbb F}
\newcommand{\NN}{\mathbb N}
\newcommand{\OOv}{\mathcal O}
\newcommand{\XX}{\mathcal X}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\cut}[2]{#1^{[#2]}}
\begin{document}
\title{\textbf{Growth Rate Spectra across Characteristics}\\[4pt]
\large Generation length for integral multilinear identities}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
The generation length of an algebra is the least number of inputs per word needed to span it from a given generating subspace. Fix a possibly infinite list of integral multilinear identities and a bound $r\ge2$ on the operation arities. We classify the exponential rates of maximal length in finite dimension, computed over the algebraic closures of the prime fields. With logarithms to base $r$, a function on the characteristics occurs exactly when it takes values in $[0,1]$ and its value at zero is both a lower bound for and the limit of its values at the primes. We prove stabilization of all generation profiles at fixed excess dimension and uniform convergence of the normalized logarithms. Conversely, one symmetric $r$-linear operation realizes every allowed spectrum over every field of the prescribed characteristic. We obtain exact lengths at every dimension, sharp identity degrees within this construction, and a characterization for computably enumerable lists.
\end{abstract}


\section{The arithmetic question}\label{sec:intro}

Can one list of identities for a commutative multiplication give linear growth in characteristic zero and exponential growth in \emph{every} positive characteristic, while each fixed dimension detects only finitely many primes? Consider the following initial values. The budget $B$ counts dimensions beyond the generating subspace. Each entry is the largest length needed to span an algebra at that budget.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Characteristic $\backslash$ $B$ & 0&1&2&3&4&5&6\\
\midrule
$0$ &1&2&4&6&8&10&12\\
$2$ &1&2&4&8&12&20&28\\
$3$ &1&2&4&6&10&14&18\\
$5$ &1&2&4&6&8&10&14\\
\bottomrule
\end{tabular}
\end{center}
For the identities giving this table, the base-two growth rate is $0$ at zero and $1/p$ at every prime $p$. At prime $p$ the first discrepancy from characteristic zero occurs at $B=p+1$. We will construct the identities explicitly in Example~\ref{ex:reciprocal}. The question is how freely one can prescribe the entire family of rates.

\subsection{Conventions and main result}
Fix an integer $r\ge2$ and a nonempty finite signature of multilinear operations with arities in $\{2,\ldots,r\}$. There is no distinguished unit. A word is a rooted tree with ordered inputs, an operation at each internal vertex and a variable at each leaf. Its degree is its number of leaves. An \emph{integral list} $\RR$ consists of identities $f=0$, where $f$ is an integer linear combination of words in the same $d\ge2$ variables, each used once in each word. The list may be infinite.

Work over a field $K$, interpreting the integer coefficients in $K$. All extremal problems concern finite-dimensional algebras satisfying $\RR$. A word of degree one is a single variable. Products are fully parenthesized throughout.

Let $S$ be a generating subspace of $A$, with $k=\dim S\ge1$. Put $F_0=0$ and let $F_j$ be the span of all values of words of degree at most $j$ on $S$. Define
\[
 L(A,S)=\min\{j:F_j=A\},\qquad
 a_j=\dim F_j/F_{j-1}.
\]
The \emph{profile} $(a_1,\ldots,a_L)$ records intervening zeros. The \emph{excess} is $b=\dim A-k$, the number of dimensions to be generated beyond $S$. For $1\le k\le N$ and $B\ge0$ put
\begin{align*}
 \Lambda_K(N,k)&=\max\{L(A,S):\dim A\le N,\ \dim S=k\},\\
 \Lambda_K(N)&=\max_{1\le k\le N}\Lambda_K(N,k),&
 M_K(B)&=\max_{k\ge1}\Lambda_K(k+B,k).
\end{align*}
Thus the constraint for $\Lambda_K(N)$ is on total dimension. For $M_K(B)$ it is on excess alone, with arbitrarily many generators allowed. The maxima exist by Lemma~\ref{lem:graded}, and zero products give length one. We suppress $\RR$ unless several lists occur together. Proposition~\ref{prop:compare} justifies the definition
\begin{equation}\label{eq:rate}
 \rho_K=\lim_{B\to\infty}\frac{\log_r M_K(B)}{B}
       =\lim_{N\to\infty}\frac{\log_r\Lambda_K(N)}{N},
 \qquad \sigma_K=(\log_2 r)\rho_K .
\end{equation}
Here the base $r$ is fixed even for a signature of smaller maximum arity. Write $\XX=\{0\}\cup\{p:p\text{ prime}\}$. A subscript $\chi\in\XX$ in place of $K$ refers to the \emph{geometric} field $\overline{\QQ}$ or $\overline{\fp}_p$. A spectrum is the function $\chi\mapsto\rho_\chi$ for a single list.

\begin{theorem}[Arithmetic classification]\label{th:main}
Fix $r\ge2$. As the finite signature of arities in $\{2,\ldots,r\}$ and the integral list vary, the possible geometric spectra are exactly the functions satisfying
\begin{equation}\label{eq:class}
 0\le\rho_0\le\rho_p\le1\quad(p\text{ prime}),\qquad
 \lim_{p\to\infty}\rho_p=\rho_0 .
\end{equation}
For each list both limits in \eqref{eq:rate} converge uniformly on $\XX$.

Conversely, for every function in \eqref{eq:class} one symmetric $r$-linear operation suffices. In every field $K$ of characteristic $\chi$, for all $k\ge1$ and $B\ge0$, the resulting list gives
\begin{equation}\label{eq:main}
 \Lambda_K(k+B,k)=M_K(B)=\Lambda_K(B+1)
 =1+(r-1)\sum_{j=0}^{B-1}r^{c_\chi(j)},
\quad c_\chi(j)=\min\{j,1+\lfloor j\rho_\chi\rfloor\}.
\end{equation}
Apart from symmetry, all defining identities are integer multiples of individual words.
\end{theorem}

Thus the unnormalized upper endpoint is $\log_2 r$. For $r=2$ the realizing operation is commutative, with no associativity assumption. Formula~\eqref{eq:main} specifies one realization. Other lists with the same spectrum can have different finite values. For example, the zero-product class has the same rate as the characteristic-zero row of the table and has length one at every budget.

\subsection{Background and scope}
Guterman and Kudryavtsev \cite{GK20,GK24} studied bounds and possible values for the length of nonassociative algebras. The fixed-field length filtration, excess budget and generator estimates that we need come from \cite{Li1,Li3}. We give the relevant arguments in Section~\ref{sec:budgets} to keep their uniformity in the field explicit. Our arithmetic question fixes the integer identities and varies the characteristic. Its growth statistic is the last degree required to span an algebra, as distinct from the dimension of a space of multilinear polynomials modulo identities.

Two established notions from word combinatorics enter the proof. A bound on the number of ones in every interval is the binary case of a bounded density constraint \cite{Stanley,GPR}. The sequence of successive differences of our bounds is a \emph{prefix normal word} in the sense of \cite{BFLRS,CLR}. Every prefix has at least as many ones as any factor of the same length. The infimum of its prefix densities is the slope used below. We use these facts to prescribe the largest possible number of leaves of a nonzero product and to attain that number by a multiplication table in the required dimension. Topological entropy, as in the computability theorem of Hochman and Meyerovitch \cite{HM}, instead measures exponential growth in the number of admissible patterns.

Section~\ref{sec:profiles} shows why no prime has to be removed from the lower bound. Sections~\ref{sec:fork} and~\ref{sec:real} turn interval counts into exact algebra lengths and encode the characteristics by integer coefficients. Section~\ref{sec:finite} determines which degree cutoff captures all identities in the resulting classes. The finite-basis classification there is confined to these classes. Section~\ref{sec:effective} treats enumerable lists in the full signature setting and distinguishes exact finite values from rates.

\section{Comparing the two dimension budgets}\label{sec:budgets}

We give the fixed-field reductions in some detail to make their dependence on the field explicit. Throughout, $r$ is the only parameter in the comparison error.

\begin{lemma}[Grading and truncation]\label{lem:graded}
Every profile is realized by a positively graded algebra $G=\bigoplus_{j\ge1}G_j$ generated by $G_1$, with $\dim G_j=a_j$. For $B,C\ge0$,
\begin{equation}\label{eq:sub}
 1\le M_K(B)\le r^B,\qquad M_K(B+C)\le M_K(B)M_K(C).
\end{equation}
For excess at most $B$, the set of possible tails $(a_2,\ldots,a_L)$ is independent of $k$ once $k\ge\max(1,rB)$.
\end{lemma}

\begin{proof}
Use $G=\gr_F A$. An operation sends filtered inputs to the filtration step indexed by their degree sum. Replacing one lift by a lower one changes the result only in a lower step. The same sum applies to every word in a multilinear identity on homogeneous inputs. Taking the top component and using multilinearity proves the identities in $G$. Images of words of degree $j$ span $G_j$. Conversely a graded algebra generated in degree one has the claimed profile with $S=G_1$.

Write $b=\dim G-\dim G_1$. In each degree above one, choose a basis among products of lower homogeneous basis vectors. This is possible by expanding words at their roots. Order these $b$ vectors by nondecreasing degrees $d_1,\ldots,d_b$ and set $d_0=1$. Then $d_i\le r d_{i-1}$ and $L=d_b$. This already gives $L\le r^b$. For $0\le i\le b$, the vectors after position $i$ span an ideal since multiplication strictly raises degree, even if $d_i=d_{i+1}$. Quotienting by it gives $d_i\le M_K(i)$. In $G$ before taking the quotient, adjoin the first $i$ vectors to $G_1$ as generators. The new excess is $b-i$. A word of degree at most $M_K(b-i)$ in these generators has old degree at most $d_i M_K(b-i)$. These words span, so $d_b\le d_i M_K(b-i)$. For $b\le B+C$ take $i=\min(b,B)$. Then $i\le B$ and $b-i\le C$, so monotonicity gives \eqref{eq:sub}.

For each chosen product record its inputs that belong to the degree-one basis. At most $rb$ distinct vectors are recorded. When $b>0$ their span generates every chosen product by induction, and therefore retains every higher component. When $b=0$ one generator suffices. Adjoining any number of independent degree-one vectors annihilating every product changes only the first entry. This proves the tail assertion.
\end{proof}

For the total budget we need a sublinear cost for retaining the last degree. We recall a simultaneous spanning argument in the spirit of \cite{Li1,Li3}. Retaining the whole tail is unnecessary here.

\begin{lemma}[Restriction of inputs]\label{lem:span}
Let $B,t,D$ be positive integers. Consider at most $B$ target spaces $W$ of dimension at most $t$, each spanned by the values of a finite family of multilinear maps $V^a\to W$, with $0\le a\le D$. Here $V$ is finite-dimensional and arity zero denotes a fixed vector. A single subspace $U\subseteq V$ of dimension at most
\[
 t+D-1+\lceil\log_2 B\rceil
\]
retains all these spans when every input is restricted to $U$.
\end{lemma}

\begin{proof}
Over a finite field of order $q$, a nonzero scalar $a$-linear form vanishes identically on at most $(q^a-1)/(q-1)$ hyperplanes, meaning on their $a$-fold powers. Indeed, choose a maximal independent set of normals to such hyperplanes and extend it to a dual basis. A tuple of basis vectors on which the form is nonzero must use the coordinate of every chosen normal. There are at most $a$ independent normals, proving the bound. Nonzero constants cause no loss.

For each target and each nonzero functional on it, choose one map on which the functional is nonzero. Loss of a span on a hyperplane forces at least one such test to vanish. There are at most
\[
 B(q^t-1)(q^D-1)/(q-1)
\]
bad hyperplanes. This is less than $(q^m-1)/(q-1)$ for $m=\dim V\ge t+D+\lceil\log_2 B\rceil$. Restrict to a good hyperplane and repeat.

Over an infinite field start with $U=0$. For each target let $E_i(U)$ be the span allowing at most $i$ arbitrary slots, with all others in $U$. Write $m_i=\operatorname{codim}_W E_i(U)$, so $m_D=0$. Whenever $m_i>m_{i+1}$, choose a value outside $E_i(U)$ with $i+1$ free slots. Varying one such slot gives a nonzero linear map $V\to W/E_i(U)$. Choose one vector outside the finitely many kernels, simultaneously for all targets and indices. Adjoining it gives
\[
 m_i^{\rm new}\le\max\{m_i-1,m_{i+1}\}.
\]
Induction on the number $\ell$ of adjunctions gives $m_i\le\max(0,t+D-1-i-\ell)$ for $i<D$. Taking $i=0$ proves the assertion.
\end{proof}

\begin{proposition}[Uniform comparison]\label{prop:compare}
There is a nondecreasing integer function $g(N)=o(N)$ depending only on $r$ such that, for all sufficiently large $N$,
\begin{equation}\label{eq:compare}
 0\le\log_r M_K(N)-\log_r\Lambda_K(N)\le g(N).
\end{equation}
In particular \eqref{eq:rate} holds and $\rho_K=\inf_{B\ge1}B^{-1}\log_r M_K(B)$.
\end{proposition}

\begin{proof}
Fix $B\ge1$ and a graded model of excess at most $B$. Put
\[
 h=\max\{1,\lfloor(\log_r B)/2\rfloor\},\qquad
 t=\lfloor B/h\rfloor,\qquad D=r^h.
\]
Among the nonzero components above degree one, call those of dimension $>t$ large and the rest small. There are fewer than $h$ large ones since $h(t+1)>B$. For each occupied degree above one, span its component by root products of smaller degrees. Recursively expand each large input by such products. Fix basis vectors in all other inputs above degree one, taking all choices, and leave degree-one slots variable. The resulting maps still span. On any branch there is the root followed by at most $h-1$ expanded vertices since degrees decrease strictly. Thus these maps have at most $D$ variable slots.

Retain the full target for a small component. For a large one compose the maps at the root with one nonzero functional on the target. Apply Lemma~\ref{lem:span} with $V=G_1$. The subalgebra generated by the resulting $U$ contains every small component and meets every large component nontrivially. Indeed, induct on degree. All fixed higher-degree inputs in the expansions are in smaller, nonlarge components already retained by induction. The restricted maps therefore take values in the subalgebra before the final functional is applied. This keeps the top degree with excess at most $B$. For length one take a single generator.

The cost $t+D+\lceil\log_2 B\rceil$ is $o(B)$, since $h\to\infty$ and $D\le\max\{r,\sqrt B\}$. Let $g(N)$ be its maximum for $1\le B\le N$, still $o(N)$. For $m=N-g(N)\ge1$ the preceding construction gives
\[
 M_K(m)\le\Lambda_K(N)\le M_K(N)\le M_K(m)M_K(g(N)).
\]
This proves \eqref{eq:compare}. Subadditivity of $\log_r M_K$ gives the infimum formula by Fekete's lemma, and \eqref{eq:compare} transfers the limit.
\end{proof}

\section{Specialization of entire profiles}\label{sec:profiles}

A profile is \emph{geometrically realizable} in characteristic $\chi$ if it occurs over the corresponding geometric field. We write $\mathcal P_\chi(N)$ for the profiles of total dimension at most $N$, and $\mathcal T_\chi(B,k)$ for the tails of excess at most $B$ and first entry $k$.

\begin{theorem}[Finite profiles]\label{th:profiles}
For any integral list and fixed $N,B$,
\[
 \mathcal P_0(N)\subseteq\mathcal P_p(N),\qquad
 \mathcal T_0(B,k)\subseteq\mathcal T_p(B,k)\quad(k\ge1)
\]
for every prime $p$. Both inclusions are equalities outside a finite set of primes depending only on the list, $N$ and $B$. For a finite list the exact exceptional sets are computable.
\end{theorem}

\begin{proof}
Fix a profile $a=(a_1,\ldots,a_d)$. By Lemma~\ref{lem:graded} it suffices to prescribe a homogeneous multiplication table on the spaces $G_j=K^{a_j}$ for $1\le j\le d$, with all higher components zero. Use integer polynomial equations in the structure constants. For each $j$, form the matrix with columns the degree-$j$ word values on the degree-one basis. Requiring a right inverse, with auxiliary entries as variables, expresses generation. Evaluate the defining identities on all homogeneous basis tuples. Identities of degree $>d$ vanish automatically.

Even for an infinite list there is a finite system with exactly the same solutions over every field. In each degree $u\le d$ the formal multilinear words in $u$ specified variables form a finite basis. The coefficient rows of all identities of this degree span a subgroup of a finite free abelian group. It is generated by finitely many of the given rows. Use those rows, after renaming variables. This argument alone gives no stopping rule for an enumeration.

By the Nullstellensatz \cite{Null}, existence of a solution over any field of characteristic $\chi$ implies existence over the algebraic closure of its prime field. If the system has no solution over $\overline{\QQ}$, its equations generate the unit ideal over $\QQ$. Clearing denominators gives a nonzero integer in the integer ideal, so only its prime divisors can admit a solution.

Suppose now that $G$ realizes $a$ over $\overline{\QQ}$. Fix \emph{any} prime $p$. Take a valuation ring $\OOv$ of $\overline{\QQ}$ dominating $\ZZ_{(p)}$ \cite[Lemma 10.50.2]{Val}. Fix a basis of $G_1$. For each $j$ let $H_j\subset G_j$ be the $\OOv$-span of all degree-$j$ word values on this basis. These finitely generated modules are free of rank $a_j$. Indeed, in any nontrivial dependence over the fraction field one coefficient divides all the others in the sense that their ratios to it belong to $\OOv$. Eliminate its vector and repeat until independent. The word values span $G_j$ over the fraction field.

Grafting words gives $\mu(H_{i_1},\ldots,H_{i_u})\subseteq H_{i_1+\cdots+i_u}$ for each operation $\mu$. The integral identities hold in the direct sum of these modules. Reduction modulo the maximal ideal retains the ranks and the spanning word values, hence generation and the entire profile. The residue field has characteristic $p$, which suffices by the preceding field-independence argument. Using the modules generated by word values avoids a loss of rank that could occur on reducing a chosen coordinate table.

There are only finitely many candidates at total dimension $N$, since $d\le r^{N-1}$. For fixed excess $B$, it is enough to take $1\le k\le\max(1,rB)$ by Lemma~\ref{lem:graded}. This gives a common exceptional set for all $k$.

For a finite list the equations can be written effectively. Over the prime field one can test the unit ideal by polynomial ideal membership. Equivalently, search in parallel for an identity expressing $1$ in the ideal and for a point over a finite extension of the prime field, enumerating number fields in characteristic zero. One of the searches terminates. In the empty generic case extract the integer certificate above and test just its prime divisors. Taking the differences of the resulting profile sets gives the exact exceptions.
\end{proof}

\begin{remark}[Rational points]\label{rem:rational}
For a model over $\QQ$, first pass to its associated graded algebra. The corresponding word spans over $\ZZ$ are finite free, and the generating words survive as spanning families after base change to \emph{every} field. For instance, if $x^2=p y$ is the only nonzero basis product over $\QQ$, the second module is generated by $p y$, whose class in $\ZZ p y/p\ZZ p y$ is nonzero. The reduction in the original $y$-coordinate would erase the product. Starting over $\overline{\QQ}$ instead gives a residue-field model, with no general descent assertion to $\fp_p$.
\end{remark}

\begin{example}[Why the geometric field matters]\label{ex:field}
Take two bilinear operations $P,Q$ subject to
\begin{align*}
 R(x,S(y,z))&=0 && (R,S\in\{P,Q\}),\\
 P(Q(x,y),z)&=Q(P(x,y),z),\\
 P(P(x,y),z)+Q(Q(x,y),z)&=0.
\end{align*}
The profile $(1,1,1)$ occurs over $K$ exactly when $-1$ has a square root in $K$. Indeed, in the associated graded algebra take basis elements $u,v,w$ of degrees $1,2,3$. Write
\[
 (P(u,u),Q(u,u))=(av,bv),\qquad
 (P(v,u),Q(v,u))=(cw,dw).
\]
Both pairs of coefficients are nonzero, since right-nested products vanish and $u$ generates. The remaining laws give $bc=ad$ and $ac+bd=0$. The pairs are proportional, so $a^2+b^2=0$ and $a\ne0$. Hence $(b/a)^2=-1$. Conversely, for $i^2=-1$, use $(a,b)=(c,d)=(1,i)$ and set all other products to zero. Only the triple $(u,u,u)$ can contribute to the left-nested identities. Thus every geometric field realizes this profile, whereas $\QQ$ and $\fp_3$ do not. This example concerns a finite profile alone.
\end{example}

\begin{corollary}[Uniformity in characteristic]\label{cor:uniform}
For every integral list, $\rho_\chi$ satisfies \eqref{eq:class} and both limits in \eqref{eq:rate} are uniform in $\chi$.
\end{corollary}

\begin{proof}
Set $f_\chi(B)=\log_r M_\chi(B)$. Theorem~\ref{th:profiles} gives $f_0(B)\le f_p(B)$, with equality off a finite set for each $B$. Taking infima of the quotients gives $\rho_0\le\rho_p$. Fix $\varepsilon>0$ and choose $b\ge1$ with $f_0(b)/b<\rho_0+\varepsilon$. Off the finite exceptional set for $b$,
\[
 \rho_0\le\rho_p\le f_p(b)/b<\rho_0+\varepsilon .
\]
This proves convergence through the primes. Write $B=ub+v$, $0\le v<b$. For the same primes,
\[
 \rho_p\le f_p(B)/B\le(uf_p(b)+v)/B
 \le \rho_0+\varepsilon+b/B.
\]
On the remaining finite set and at zero use pointwise convergence. This proves uniform convergence for $M$, and \eqref{eq:compare} gives it for $\Lambda$.
\end{proof}

The exceptional set above depends on the chosen accuracy. It need not contain all primes with $\rho_p>\rho_0$. If $\rho_{\QQ}=\rho_0$, the comparison in Remark~\ref{rem:rational} and the geometric upper bound squeeze the rates over \emph{arbitrary} fields of characteristic $p$ to $\rho_0$ as $p\to\infty$. In fact if $\operatorname{char}K_i=p_i\to\infty$ and $N_i\to\infty$, then
\[
 \frac{\log_r\Lambda_{\QQ}(N_i)}{N_i}
 \le \frac{\log_r\Lambda_{K_i}(N_i)}{N_i}
 \le \frac{\log_r\Lambda_{p_i}(N_i)}{N_i}.
\]
Under the same hypothesis the left and right sides tend to $\rho_0$, the latter by uniformity. The argument also works for $M$.

\section{From interval counts to algebra length}\label{sec:fork}

\subsection{Encoding a path restriction}
Call $c:\NN_0\to\NN_0$ \emph{admissible} if
\begin{equation}\label{eq:admissible}
 c(0)=0,\qquad c(i+1)-c(i)\in\{0,1\},\qquad
 c(i+j)\le c(i)+c(j).
\end{equation}
The increments $w_i=c(i)-c(i-1)$ form a binary word. Its first $n$ letters contain $c(n)$ ones, while any $n$ consecutive letters after position $i$ contain $c(i+n)-c(i)$ ones. Thus the last inequality of \eqref{eq:admissible} is precisely prefix normality \cite{BFLRS,CLR}. By subadditivity the slope is
\[
 \alpha(c)=\lim_{n\to\infty}c(n)/n=\inf_{n\ge1}c(n)/n.
\]
The infimum need not be attained.

Use a single symmetric $r$-linear operation $\mu$. Symmetry means invariance under all permutations of the inputs. An internal vertex of its tree is a \emph{fork} if at least two children are internal. On every downward path we require every interval of $n$ consecutive internal vertices to contain at most $c(n)$ forks. The last vertex of the interval can be a fork, even though its children are outside the interval.

Here is a finite collection of tests for each pair $1\le t\le n$. Take a chain of $n$ internal vertices, mark any $t$ of them and complete the tree as follows.
\begin{itemize}
\item At a marked nonterminal vertex, use one extra internal child besides the next vertex of the chain.
\item At a marked terminal vertex, use two internal children.
\item Fill the remaining slots with distinct variables, including all slots of the extra children.
\end{itemize}
Take all choices of input positions. Denote the resulting words by $\mathcal Z(n,t)$. Each has $n+t$ internal vertices, plus one if the terminal vertex is marked. A word with $u$ internal vertices has degree $1+(r-1)u$.

Let $\FF_c$ be the class defined by symmetry and the zero identities for $\mathcal Z(n,c(n)+1)$ whenever $c(n)<n$. Every violation contains one of these words as a subtree after substitution of words for its leaves. Indeed, choose the offending interval, select the required forks and retain only the indicated children. Conversely substitution preserves all the marked forks. Thus a violating word vanishes in every algebra in $\FF_c$. The argument uses no division by a permutation count.

\begin{theorem}[Exact length]\label{th:fork}
Over any field, the class $\FF_c$ satisfies
\begin{equation}\label{eq:fork}
 \Lambda_K(k+B,k)=M_K(B)=\Lambda_K(B+1)=S_c(B),
 \qquad S_c(B)=1+(r-1)\sum_{j=0}^{B-1}r^{c(j)}.
\end{equation}
The normalized rate is $\alpha(c)$. For each $B$, a one-generator integral table of rank $B+1$ attains $S_c(B)$ after base change to every field.
\end{theorem}

\begin{proof}
Pass to the graded algebra in Lemma~\ref{lem:graded}. Take a nonzero word of top degree on degree-one inputs. From its root descend to a child of greatest leaf count, breaking ties arbitrarily. The $h$ internal vertices visited have strictly decreasing degrees above one and give nonzero homogeneous values, so $h\le B$. Write $b_i$ for the fork indicator at the $i$th vertex from the root. If $\ell$ and $\ell'$ are the leaf counts before and after one step, then
\[
 \ell-1\le r^{b_i}(\ell'-1)+(r-1).
\]
At a nonfork all other children are leaves. At a fork each child has at most $\ell'$ leaves. Iterating to a leaf and writing $s_j=\sum_{i=1}^j b_i$ yields
\[
 L\le 1+(r-1)\sum_{j=0}^{h-1} r^{s_j}\le S_c(B),
\]
since every prefix satisfies $s_j\le c(j)$. The empty path gives length one.

For the matching table write $w_i=c(i)-c(i-1)$ for $1\le i\le B$. Reverse this length-$B$ prefix $w$ to get $v_i=w_{B+1-i}$, which obeys the same interval bounds. On a free integral module with basis $e_0,\ldots,e_B$ prescribe the following nonzero products and their permutations. All unlisted products are zero.
\begin{equation}\label{eq:ladder}
 \begin{cases}
 \mu(e_{i-1},e_0,\ldots,e_0)=e_i &\text{if }v_i=0,\\
 \mu(e_{i-1},\ldots,e_{i-1})=e_i &\text{if }v_i=1.
 \end{cases}
\end{equation}
The two rules agree for $i=1$. In a nonzero basis evaluation no internal child can output $e_0$. Thus on moving to an internal child the index drops by one, and a fork at output $e_i$ forces $v_i=1$. Reading down the path therefore gives a sequence of fork indicators bounded entrywise by a contiguous block of $w$. Every interval respects $c$. Multilinearity now verifies the defining zeros on arbitrary inputs.

The algebra is generated by $e_0$. Give it degrees $d_0=1$ and
\[
 d_i-1=r^{v_i}(d_{i-1}-1)+(r-1).
\]
These are strictly increasing, and \eqref{eq:ladder} is homogeneous. Expanding from $d_B$ downward uses the successive prefix sums of $w$, so $d_B=S_c(B)$. The grading excludes a shorter expression spanning the top vector. Add $k-1$ annihilating generators for prescribed $k$ and use monotonicity of $S_c$ for the total dimension assertion. Finally
\[
 r^{c(B-1)}\le S_c(B)\le r B\, r^{c(B-1)}\qquad(B\ge1).
\]
Subadditivity of $c$ gives the claimed rate.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.73cm,y=.79cm,
 op/.style={circle,draw=ink,fill=white,minimum size=5.7mm,inner sep=.6pt,font=\small},
 fork/.style={op,fill=ink,text=white},leaf/.style={font=\small,inner sep=1.3pt}]
\foreach \x/\y/\z/\t in {0/0/-2.8/-1,0/0/2.8/-1,-2.8/-1/-4.45/-2,-2.8/-1/-1.9/-2,2.8/-1/4.45/-2,2.8/-1/1.9/-2,-1.9/-2/-3.1/-3,-1.9/-2/-.7/-3,1.9/-2/3.1/-3,1.9/-2/.7/-3}
\draw[ink!65] (\x,\y)--(\z,\t);
\foreach \x in {-3.1,-.7,.7,3.1}{
 \foreach \dx in {-.50,.50}{
  \draw[ink!65] (\x,-3)--({\x+\dx},-4) node[leaf,fill=white] {$e_0$};}}
\draw[ink,very thick] (0,0)--(-2.8,-1)--(-1.9,-2)--(-3.1,-3);
\node[fork] at (0,0) {$e_4$};
\foreach \x in {-2.8,2.8}{\node[op] at (\x,-1) {$e_3$};}
\foreach \x in {-4.45,4.45}{\node[leaf,fill=white] at (\x,-2) {$e_0$};}
\foreach \x in {-1.9,1.9}{\node[fork] at (\x,-2) {$e_2$};}
\foreach \x in {-3.1,-.7,.7,3.1}{\node[op] at (\x,-3) {$e_1$};}
\node[anchor=west,align=left,text=ink] at (5.3,-2) {$e_1=e_0^2,\quad e_2=e_1^2$\\[5pt]$e_3=e_2e_0,\quad e_4=e_3^2$\\[8pt]$w=1010,\quad v=0101$\\[5pt]$(d_0,\ldots,d_4)=(1,2,4,5,10)$};
\end{tikzpicture}
\caption{A binary table at $B=4$ with $c(1),\ldots,c(4)=1,1,2,2$. Filled vertices are forks. The highlighted path reads $1010$ from the root. The ten leaves are all evaluated at the same generator.}\label{fig:tree}
\end{figure}

\begin{corollary}[Recovering the path bounds]\label{cor:recover}
The function $M_K$ determines $c$ by
\begin{equation}\label{eq:diff}
 M_K(n+1)-M_K(n)=(r-1)r^{c(n)}.
\end{equation}
Moreover $c(n)$ is attained by actual forks on a length-$n$ interval of a nonzero word in a finite integral table valid over all fields.
\end{corollary}
\begin{proof}
Subtract consecutive sums in \eqref{eq:fork}. For the second assertion use $B=n+1$ in \eqref{eq:ladder} and recursively expand $e_B$ in $e_0$. At each of the first $n$ levels of a longest path the index is at least two, so each bit $1$ produces an actual fork. The bottom product, at index one, is outside the interval.
\end{proof}

\section{One list for all characteristics}\label{sec:real}

\begin{theorem}[Simultaneous realization of the classes]\label{th:mask}
Let $c_\chi$ be admissible for every $\chi\in\XX$. There exists a single integral list defining exactly $\FF_{c_\chi}$ over every field of characteristic $\chi$ if and only if, for every $n$,
\begin{equation}\label{eq:point}
 c_0(n)\le c_p(n)\quad\text{for all }p,\qquad
 c_p(n)=c_0(n)\quad\text{for all but finitely many }p .
\end{equation}
Necessity holds even for integral polynomial identities with repeated variables if the classes agree just on finite-dimensional algebras over the prime fields.
\end{theorem}

\begin{proof}
For sufficiency impose symmetry. For each $n$ and each $c_0(n)<t\le n$ put
\begin{equation}\label{eq:mask}
 m(n,t)=\prod_{\{p:\ c_p(n)\ge t\}}p,\qquad
 m(n,t)T=0\quad(T\in\mathcal Z(n,t)).
\end{equation}
An empty product is $1$. By \eqref{eq:point} these are nonzero integers. In characteristic $\chi$ the scalar is nonzero precisely for $t>c_\chi(n)$. This gives exactly the required tests, with redundant larger counts.

Conversely use the integral table of Corollary~\ref{cor:recover} attaining $c_0(n)$ forks. Every given polynomial vanishes on this table over $\QQ$ and therefore on integer inputs over $\ZZ$. Reduction gives a model over each $\fp_p$. The witnessing word still evaluates to a basis element after reduction, so $c_p(n)\ge c_0(n)$. Suppose infinitely many primes allow more forks at $n$. There are only finitely many binary strings for the tables of length $n+1$ in Corollary~\ref{cor:recover}. One fixed table occurs at infinitely many such primes. Its fully expanded $e_{n+1}$ has more than $c_0(n)$ forks in the indicated interval and remains nonzero over $\QQ$. Each coordinate of each defining polynomial evaluated on any integer inputs is divisible by infinitely many primes, hence zero. Vanishing on the integer grid implies vanishing over $\QQ$, by induction on the number of scalar coordinates. This contradicts the bound $c_0(n)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Necessity and uniformity are Corollary~\ref{cor:uniform}. For $0\le x\le1$ put
\begin{equation}\label{eq:round}
 c_x^*(n)=\min\{n,1+\lfloor nx\rfloor\}.
\end{equation}
This function starts at zero and has increments zero or one. If $c_x^*(i)=i$, the increment bound gives subadditivity at $i+j$. The same holds with $i$ and $j$ exchanged. In the remaining case use $\lfloor(i+j)x\rfloor\le\lfloor ix\rfloor+\lfloor jx\rfloor+1$. Also $nx\le c_x^*(n)\le nx+1$, so its slope is $x$.

For fixed $n$ the function of $x$ in \eqref{eq:round} is nondecreasing and constant on a sufficiently short interval to the right of each $x<1$. Thus $c_\chi=c^*_{\rho_\chi}$ satisfies \eqref{eq:point}, including at rational thresholds. Apply Theorems~\ref{th:mask} and~\ref{th:fork}. This proves \eqref{eq:main}. In this realization the infimum formula and the estimates in the proof of Theorem~\ref{th:fork} give
\[
 0\le B^{-1}\log_r M_K(B)-\rho_\chi
 \le (2+\log_r B)/B\qquad(B\ge1)
\]
uniformly even over the prescribed spectra.
\end{proof}

\begin{example}[A different first discrepancy at every prime]\label{ex:reciprocal}
Set $r=2$, $\rho_0=0$ and $\rho_p=1/p$. For $n\ge1$ the generic bound is one. The entire list consists of commutativity and
\[
 \biggl(\prod_{p\le n/(t-1)}p\biggr) T=0
 \qquad(2\le t\le n,\ T\in\mathcal Z(n,t)).
\]
Indeed $c_p(n)\ge t$ precisely when $p\le n/(t-1)$. With $B\ge1$ this gives
\[
 M_0(B)=2B,\qquad
 M_p(B)=2+\sum_{j=1}^{B-1}2^{1+\lfloor j/p\rfloor}.
\]
The values agree through $B=p$ and differ by two at $B=p+1$. The discrepancy in rates is positive for every $p$, yet at any fixed $B$ the exceptional primes are exactly those below $B$. Restricting the prime products to any chosen subset gives precisely that subset as the primes of positive rate.
\end{example}

\begin{remark}
The offset in \eqref{eq:round} handles a one-sided arithmetic issue. The alternative $\lceil nx\rceil$ has the same slope but jumps immediately to the right at integer values of $nx$. For instance $x=0$ and $x_p=1/p$ would then disagree already at $n=1$ for every prime, contrary to \eqref{eq:point}.
\end{remark}

\section{How much identity degree is necessary?}\label{sec:finite}

We fix the signature consisting of one $r$-linear operation. In the ambient class this operation is arbitrary, so symmetry counts toward the degree of a basis. A polynomial is a finite linear combination of words without constant terms. A variable may occur several times, and the total degree is the largest leaf count of a term with nonzero coefficient. By a basis we mean a set of identities defining the specified class.

Stanley \cite{Stanley} studied when bounded density constraints define a shift of finite type, as discussed also in \cite{GPR}. Our question concerns the degree in \emph{leaves} of arbitrary polynomial identities defining the algebra class. In particular a lower bound must rule out shortcuts using linear combinations or repeated variables.

\subsection{Short intervals and short identities}

For $D\ge1$ define
\[
 \cut cD(n)=\min\left\{\sum_{j=1}^s c(n_j):
          \sum_{j=1}^s n_j=n,\quad 1\le n_j\le D\right\},
 \qquad \cut c0(n)=n,
\]
using the empty composition at zero. These functions are admissible. Concatenation gives subadditivity, shortening the last part gives monotonicity, and appending a unit gives the increment bound. We have $\cut cD\ge c$ with equality through $D$. Splitting intervals into parts shows that the restrictions through $D$ are equivalent to all restrictions for $\cut cD$. The slope for $D\ge1$ is $\min_{1\le j\le D}c(j)/j$, by weighted averaging and repetition of a minimizing part.

Call $n\ge1$ \emph{essential} if
\begin{equation}\label{eq:essential}
 c(n)<n,\qquad c(n)<c(i)+c(n-i)\quad(1\le i<n).
\end{equation}
Set
\[
 d_c(n)=1+(r-1)(n+c(n)+2).
\]

\begin{lemma}[A shortest violation]\label{lem:short}
If a path violates its restrictions, take a shortest violating interval within it, of length $n$. It has exactly $c(n)+1$ forks, both endpoints are forks, and $n$ is essential. The test obtained by marking all its forks has degree $d_c(n)$.
\end{lemma}
\begin{proof}
Deleting an endpoint leaves at most $c(n-1)\le c(n)$ forks, with the empty interval allowed. Thus the offending count is exactly $c(n)+1$ and neither endpoint can be unmarked. Each proper split has two allowed pieces, so their bounds sum to at least $c(n)+1$. The count also implies $c(n)<n$. Marking the terminal vertex costs one extra internal vertex, giving $n+c(n)+2$ in total.
\end{proof}

\begin{theorem}[Exact degree cutoff]\label{th:degree}
Let $m\ge r$ and $D=\max(\{0\}\cup\{n\ge1:d_c(n)\le m\})$. Over any field $K$, the class defined by \emph{all} polynomial identities of total degree at most $m$ valid in $\FF_c$ is exactly $\FF_{\cut cD}$. The equality holds both for all algebras and when both sides are restricted to finite-dimensional algebras and the identities are tested only there.
\end{theorem}

\begin{proof}
The degree cutoff includes symmetry. Each forbidden test for an interval of length at most $D$ contains a shortest violation within that interval. By Lemma~\ref{lem:short} and strict increase of $d_c$, the test for the shorter violation has degree at most $m$. It vanishes under all substitutions, forcing the original test to vanish as well. This proves inclusion in $\FF_{\cut cD}$.

Conversely let $A\in\FF_{\cut cD}$. Write $T_m=tK[t]/(t^{m+1})$, the nonunital algebra spanned by $t,\ldots,t^m$, and give $A\otimes T_m$ the operation
\[
 \mu(a_1\otimes u_1,\ldots,a_r\otimes u_r)
   =\mu(a_1,\ldots,a_r)\otimes u_1\cdots u_r.
\]
It belongs to $\FF_c$. Indeed a defining zero of degree above $m$ vanishes in the second factor. In one of degree at most $m$, a shortest violation yields an embedded test of degree $d_c(n)\le m$, hence $n\le D$. This already vanishes in $A$. Symmetry is preserved.

For a polynomial identity $f=\sum_{j=1}^m f_j$ of $\FF_c$, grouped by total degree, substitute $a_i\otimes t$. The value is $\sum_j f_j(a_1,\ldots,a_s)\otimes t^j=0$. Independence of the $t^j$ proves the identity in $A$. This works with repeated variables over finite fields and keeps finite dimensionality.
\end{proof}

\subsection{The optimal degree and the role of the denominator}

\begin{corollary}[Finite bases]\label{cor:finite}
The class $\FF_c$ has a finite identity basis if and only if $\alpha=\inf_{n\ge1}c(n)/n$ is attained. In the finite case the least possible maximum degree is
\begin{equation}\label{eq:least}
 \max\bigl(\{r\}\cup\{d_c(n): n\ \text{essential}\}\bigr).
\end{equation}
It suffices to use symmetry and the tests at essential lengths with both endpoints marked.
\end{corollary}

\begin{proof}
We have $c=\cut cD$ exactly when no essential length exceeds $D$. For an essential $n>D$, every composition into shorter parts has cost strictly above $c(n)$ by the first split. For $D=0$ use $c(n)<n$. Conversely, for $n>D$ that is not essential, either $c(n)=n$ or there is an equality split. Induct on $n$ using $\cut cD(n)\le n$ and subadditivity. By \eqref{eq:diff} unequal bounds yield distinct classes. Thus Theorem~\ref{th:degree} proves the lower bound. No identity below degree $r$ can enforce symmetry, since only linear terms are available and all zero-product spaces are allowed. Lemma~\ref{lem:short} proves sufficiency of the indicated finite tests whenever the essential lengths are bounded.

Finite closure implies attainment by the slope formula, including the unrestricted case $c(n)=n$. Conversely suppose $\alpha=c(q)/q$. For each $0\le j<q$, the integers $c(j+tq)-t c(q)$ are nonincreasing by subadditivity and bounded below by $j\alpha$. They eventually stabilize. Consequently $c(n)=c(n-q)+c(q)$ for all sufficiently large $n$, excluding all sufficiently large essential lengths.
\end{proof}

\begin{remark}[A finite witness for each necessary degree]\label{rem:witness}
If $n$ is essential, let $b=c^{[n-1]}$. Then $b(n)=c(n)+1$. For $n>1$, every shorter-part composition costs at least $c(n)+1$, and the split $(n-1)+1$ costs at most that much. For $n=1$ the assertion follows from $c(1)=0$. Apply \eqref{eq:ladder} to $b$ with $B=n+1$. Since $d_c$ is strictly increasing, Theorem~\ref{th:degree} at $m=d_c(n)-1$ shows that this $(n+2)$-dimensional algebra satisfies every identity of $\FF_c$ of degree below $d_c(n)$. The first $n$ levels of a longest path in the word for $e_{n+1}$ have $c(n)+1$ forks by Corollary~\ref{cor:recover}. All shorter intervals are legal. Marking those forks gives a degree-$d_c(n)$ test that fails, since the larger word containing it is nonzero.
\end{remark}

\begin{theorem}[Sharp degree within the classes $\FF_c$]\label{th:sharp}
For the families satisfying \eqref{eq:point}, a single finite integral basis for the specified classes exists if and only if every slope is attained and only finitely many $c_p$ differ as functions from $c_0$. In this case the optimum is the maximum of the individual bounds \eqref{eq:least}.

Consequently the spectra obtainable by finite lists defining such classes have rational values, with $\rho_0\le\rho_p$ and only finitely many exceptions to equality. All these spectra occur. Among these realizations the least maximum degree is $\max_{\chi\in\XX} H_r(\rho_\chi)$, where for reduced fractions
\begin{equation}\label{eq:height}
 H_r(1)=r,\qquad H_r(a/q)=1+(r-1)(q+a+2)\quad(0\le a/q<1).
\end{equation}
\end{theorem}

\begin{proof}
A common degree bound limits all essential lengths by \eqref{eq:least}. Each function is then determined by the same finite initial interval, so \eqref{eq:point} leaves only finitely many primes $p$ for which $c_p\ne c_0$ as functions. For the converse always include the symmetry identities. Take the union of the finitely many pairs $(n,t)$ with $n$ essential for some fiber and $t=c_\chi(n)+1$ in that fiber. Use \eqref{eq:mask} at those pairs with both endpoints marked. The generic bound is below each selected $t$. Every fiber receives all required shortest tests and any additional active test is valid there. The degree for each pair is the degree required in its selecting fiber. The lower bound follows by restriction to individual fields.

Now suppose $\alpha=a/q<1$ is attained, and let $j$ be the first attaining index. Then $q$ divides $j$, and an equality split of $c(j)$ would force both shorter ratios to equal $\alpha$. Thus $j$ is essential, giving the lower bound $d_c(j)\ge H_r(\alpha)$. Conversely $c(n)=\lceil n\alpha\rceil$ is admissible and $c(n+q)=c(n)+a$. All essential lengths are at most $q$, with $q$ itself essential. For $\alpha=1$ symmetry alone suffices. The ceilings respect the ordering in the statement, and finitely many exceptional primes ensure \eqref{eq:point}.
\end{proof}

\begin{example}[Why degree seven is necessary]\label{ex:seven}
Let $r=2$ and $c(n)=\lceil n/3\rceil$. At the essential length $3$ the witness of Remark~\ref{rem:witness} is exactly Figure~\ref{fig:tree}, since $c^{[2]}(1),\ldots,c^{[2]}(4)=1,1,2,2$. This five-dimensional table satisfies all identities through degree six. Yet
\[
 (x_1x_2)\bigl(x_3((x_4x_5)(x_6x_7))\bigr)=0
\]
is an identity of $\FF_c$ and fails in the table. The root and the third vertex along the right branch are forks. Setting $x_1=e_2$ and $x_2=\cdots=x_7=e_0$ gives $e_4\ne0$.

The right-continuous choice \eqref{eq:round} at the same slope $1/3$ has no finite basis. In fact $c_x^*(n)>nx$ for all $n\ge1$ whenever $x<1$. Specifying a rate and specifying all finite lengths impose different constraints.
\end{example}

Theorem~\ref{th:sharp} does not classify arbitrary finite lists outside the classes $\FF_c$.

\section{Effective spectra}\label{sec:effective}

Throughout this section, \emph{enumerable} means computably enumerable. An enumerable list need not come with a procedure for deciding when the identities up to a given degree are complete. We separate these requirements. Write
\[
 D(m)=\{0\}\cup\{p:p\nmid m\}\quad (m\ge1).
\]
These are the nonempty basic open sets of $\operatorname{Spec}\ZZ$. Say that the \emph{strict sublevel sets are effectively open} if one algorithm enumerates pairs $(q,m)\in\QQ\times\NN_{\ge1}$ such that for each $q$
\begin{equation}\label{eq:open}
 \{\chi:\rho_\chi<q\}=\bigcup_{(q,m)\ \text{enumerated}}D(m).
\end{equation}
In particular an announcement that includes the generic point certifies a whole cofinite set of primes at once.

\begin{theorem}[Effective classification]\label{th:effective}
A function $\XX\to[0,1]$ is the geometric spectrum of a computably enumerable integral list if and only if it satisfies \eqref{eq:open}. The realizing list may use one symmetric operation and achieve \eqref{eq:main} over all fields.
\end{theorem}

\begin{proof}
Write $\RR=\bigcup_s\RR_s$ in increasing computable finite stages. At each fixed $B$, some finite stage gives $M_{\RR_s,K}(B)=M_{\RR,K}(B)$ simultaneously over all fields. To see this, choose a stage containing the finite sets of integer rows of Theorem~\ref{th:profiles} through degree $r^B$. Take an arbitrary model of that stage with excess at most $B$ and pass to its associated graded algebra by Lemma~\ref{lem:graded}. Its top degree is at most $r^B$, so all higher identities vanish there. The selected rows give the remaining identities by integral linear combination. Thus the graded model realizes the same profile for the full list. The stage is independent of the field and of the number of generators, but it need not be recognizable. Consequently
\[
 \rho_\chi=\inf_{B\ge1,\,s\ge1} B^{-1}\log_r M_{\RR_s,\chi}(B).
\]
For each $s,B$ compute the generic value of $M$ and its finite list of exceptions by Theorem~\ref{th:profiles}. For rational $q$ the strict comparison with $r^{Bq}$ is an integer comparison after taking powers and clearing denominators. If the generic value fails the strict upper bound, all primes fail it. Otherwise the successful characteristics form $D(m)$, where $m$ is the product of the finitely many failing primes. Enumerate over $s,B,q$ to obtain \eqref{eq:open}.

Conversely \eqref{eq:open} implies \eqref{eq:class}, since every nonempty right side contains zero and all but finitely many primes. Impose symmetry. For every announcement $(q,m)$ enumerate, by dovetailing, the rows
\[
 mT=0,\quad T\in\mathcal Z(n,t),\qquad 1\le t\le n,\quad q=(t-1)/n.
\]
In characteristic $\chi$ some such coefficient is active for $(n,t)$ exactly when $\rho_\chi<(t-1)/n$, equivalently $t>c_{\rho_\chi}^*(n)$. Strictness keeps the correct value at equality. Theorem~\ref{th:fork} gives \eqref{eq:main}.
\end{proof}

\begin{example}[Computable values without effective open sets]\label{ex:halting}
Index the primes $p_{e,s}$ by a computable bijection from pairs of nonnegative integers with computable inverse. Fix an effective numbering of machines run on empty input. Put $\rho_0=0$ and give $p_{e,s}$ the value $2^{-e-1}$ if machine $e$ first halts at step $s$, and zero otherwise. The coordinates are uniformly computable by finite simulation. The values tend to zero since each $e$ contributes at most one nonzero coordinate.

If \eqref{eq:open} held, one could wait for the first announcement $D(m)$ at threshold $q=2^{-e-1}$. It must occur since $0$ is in the sublevel set. If machine $e$ halts at step $s$, then $p_{e,s}$ must divide $m$, because its rate equals the threshold. Factoring $m$ and testing those finitely many candidate steps would decide halting. Thus this spectrum satisfies Theorem~\ref{th:main} but has no enumerable realization.
\end{example}

\subsection{Three different algorithmic requirements}

\emph{Literal membership} refers to integer coefficient rows in a fixed word order, combining like terms but retaining common integer factors. For any enumeration of nonzero rows, replace a row $f$ issued at stage $s\ge1$ by $(2s+1)f$ and $(2s+2)f$. Subtraction recovers $f$ over every field. The largest absolute coefficient of a proposed nonzero row bounds the stages one must simulate. Thus literal membership can be decidable with no change in any model or budget. This argument depends on retaining the coefficients.

Call a presentation \emph{effective by degree} if one algorithm, given $m$, produces a complete finite set of its defining rows through degree $m$ after renaming to a fixed alphabet in each degree. We allow replacement by rows with the same integral span in each degree. This specifies the relation modules, independently of redundant rows in a chosen enumeration. For example, a list can contain $f$ and also $(e+2)f$ for $e$ in an undecidable enumerable set, for a fixed nonzero $f$. Its integral span is generated by $f$ alone, although literal membership in that listing is undecidable.

\begin{proposition}[Exact budgets and degree information]\label{prop:exacteff}
For admissible functions satisfying \eqref{eq:point}, the geometric budgets $M_\chi(B)=S_{c_\chi}(B)$ admit an integral presentation effective by degree if and only if one can compute, given $n$, the integer $c_0(n)$ and the complete finite table of primes and values where $c_p(n)\ne c_0(n)$.
\end{proposition}
\begin{proof}
The profile algorithm needs defining rows only through $r^{n+1}$ for budgets $n,n+1$. Compute both generic maxima and their finite exception tables. Formula~\eqref{eq:diff} then recovers the desired data by exact integer arithmetic. Conversely the tables compute \eqref{eq:mask}. Only finitely many $n$ can contribute words of degree at most $m$, since each contains a chain of $n$ internal vertices.
\end{proof}

For rates alone there is no analogous loss. The following construction applies beyond symmetric operations.

\begin{theorem}[Delaying the relations]\label{th:delay}
Every enumerable integral list $\RR$ admits a presentation of a possibly larger class in the same signature. This presentation is effective by degree and preserves the rate over every field. The new class has a decidable polynomial identity theory over each computable field, for polynomials given by their coefficients and words.
\end{theorem}

\begin{proof}
Fix increasing finite stages $\RR_s$ as in Theorem~\ref{th:effective}. At step $d$ take a row of $\RR_d$, substitute words for its variables, and insert the result in a word context. Keep all results of total degree exactly $d$, counting the leaves of the context as well. Repeat for every row of $\RR_d$. A context is a word with one distinguished hole in which the substituted row is placed, and may consist of just that hole. Use disjoint fresh variables for the inserted words and the other leaves of the context. Use the same substitution and renaming in every term of the row, and take all bijections to $d$ standard names. Take the union of these finite computable sets as $\mathcal D$. Every $\RR$-model satisfies $\mathcal D$. A finite initial set of identities, such as symmetry, can be retained from the start by putting it in every $\RR_d$.

For each $s\ge1$ we claim
\begin{equation}\label{eq:delay}
 M_{\RR,K}(B)\le M_{\mathcal D,K}(B)
 \le \max\{s-1,M_{\RR_s,K}(B)\}.
\end{equation}
Pass to a graded $\mathcal D$-model $G$ generated in degree one and let $I$ be the ideal generated by values of $\RR_s$. By multilinearity it is spanned by homogeneous evaluations in contexts and has zero degree-one component. It also has zero component in every degree $j\ge s$. Indeed expand all homogeneous inputs and all other context entries as linear combinations of words in degree-one generators. Each resulting degree-$j$ expression is an evaluation of a row included at stage $j$, since $\RR_s\subseteq\RR_j$. Distinct leaf names can receive equal inputs. If the top degree is at least $s$, it therefore survives in $G/I$. This quotient satisfies $\RR_s$, is generated by the same first component, and has no greater excess. Smaller top degrees are covered by $s-1$. This proves \eqref{eq:delay}.

Taking rates gives $\rho_{\RR,K}\le\rho_{\mathcal D,K}\le\rho_{\RR_s,K}$ for every $s$. Fixed-budget stabilization and the infimum formula of Proposition~\ref{prop:compare} give $\inf_s\rho_{\RR_s,K}=\rho_{\RR,K}$.

Finally, assume the field operations and equality are computable. For a polynomial of degree at most $m$ without a constant term, take the free word algebra on its variables truncated above $m$. Quotient by the span of the defining rows through $m$ substituted by words in all contexts of total degree at most $m$, allowing repeated labels. This span is an ideal by construction. Multilinearity and positive input degrees imply that the quotient satisfies all defining rows. A nonzero class of the polynomial thus has a finite-dimensional witness. A zero class expresses it, degree by degree, as a sum of genuine consequences, since each substituted row is homogeneous and no term of a retained row was lost to truncation. Finite linear algebra decides the test. This last argument applies to every presentation effective by degree.
\end{proof}

\begin{remark}[A limitation on exactness]\label{rem:limit}
Let $H$ be an undecidable computably enumerable set of nonnegative integers and put $\beta=1-\sum_{e\in H}4^{-e-1}$. This real has computable decreasing rational approximations but is not computable. Given the earlier digits, the sum of all weights after index $e$ is only one third of its weight, so sufficiently accurate approximations would decide membership successively. Set $\rho_2=\beta$ and all other values to zero. For $q>0$ announce $D(2)$ and also $D(1)$ once an approximation is below $q$. This gives \eqref{eq:open}. If the budgets in \eqref{eq:main} had a presentation effective by degree, Proposition~\ref{prop:exacteff} would compute $c^*_\beta(n)/n$ within $1/n$ of $\beta$, a contradiction.

Even decidability of the multilinear identity theory over $\fp_2$ alone is impossible for these exact budgets. Otherwise enumerate the finitely many multilinear coefficient rows over $\fp_2$ in each given degree and decide which are identities. These tests contain the reduced defining rows and are valid on every finite-dimensional geometric model in characteristic two. Indeed its finitely many structure constants lie in a finite extension of $\fp_2$, as do the coordinates of any proposed counterexample after enlarging the extension. Restriction of scalars would then give a finite-dimensional counterexample over $\fp_2$. Applying the profile algorithm in characteristic two through degree $r^B$ would compute $M_2(B)$, again computing $\beta$. Theorem~\ref{th:delay} can preserve this spectrum with decidable identities only by changing some finite lengths.
\end{remark}

\subsection{Which primes can have positive rate?}

\begin{corollary}\label{cor:support}
For enumerable integral lists with $\rho_0=0$, the sets of primes of positive geometric rate are exactly the $\Sigma^0_2$ sets. The same holds for lists effective by degree with decidable identity theory over computable fields.
\end{corollary}
\begin{proof}
Index the primes $p_e$ increasingly from $e=0$. By \eqref{eq:open}, positivity means that for some $m\ge1$ no stage ever announces an open set at threshold $2^{-m}$ containing $p_e$. This has the form $\exists m\,\forall s$ with a decidable predicate.

Conversely let the required indices be $\{e:\exists i\,\forall t\,R(e,i,t)\}$ for a decidable predicate, with indices nonnegative. Set $\rho_0=0$ and
\[
 \rho_{p_e}=\sup\bigl(\{0\}\cup
  \{2^{-e-i-2}:\forall t\ R(e,i,t)\}\bigr).
\]
At stage $s$ take the maximum of $2^{-e-s-3}$ and the weights for $i\le s$ surviving the tests $t\le s$. These upper bounds decrease to the displayed value. For rational $q>0$, only finitely many $e$ have $2^{-e-2}\ge q$. Fix a computable enumeration of the positive rationals. At stage $s$ treat the first $s+1$ thresholds. For each of them announce $D(m)$ with $m$ the product of the primes among those indices whose current upper bound is at least $q$. For $q\le0$ announce nothing. This gives exactly \eqref{eq:open}. Apply Theorems~\ref{th:effective} and~\ref{th:delay}.
\end{proof}

The cofinite condition in Theorem~\ref{th:main} concerns a fixed positive gap from the generic rate. Even with decidable identities, the primes carrying any positive gap at all can therefore have the full complexity described by Corollary~\ref{cor:support}.

\clearpage
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\small\raggedright}

\end{document}